\documentclass[11pt]{article}

\usepackage[letterpaper,left=1.12in,right=1.12in,top=1.00in,bottom=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\usepackage{cite}

\hypersetup{
	colorlinks=true,
	linkcolor=blue,
	pdftitle={The Bollobás–Thomason conjecture on hypergraph partitions},
	filecolor=blue,
	urlcolor=blue,
	citecolor=cyan,
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{claim}[theorem]{Claim}

\allowdisplaybreaks
\numberwithin{equation}{section}

\newcommand{\calA}{\mathcal A}
\newcommand{\calB}{\mathcal B}
\newcommand{\calF}{\mathcal F}
\newcommand{\calL}{\mathcal L}
\newcommand{\calU}{\mathcal U}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm{d}}

\begin{document}

\title{The Bollob\'as--Thomason conjecture on hypergraph partitions}

\author{Jiabao Yang\footnote{Email: jbyang1215@nju.edu.cn}\\
\small{School of Mathematics, Nanjing University, Nanjing 210093, P.R. China}}
\date{}

\maketitle

\begin{abstract}
Bollob\'as and Thomason conjectured that every $k$-uniform hypergraph with $m$ edges has a $k$-partition in which each class meets at least $km/(2k-1)$ edges.
In this paper, we prove this conjecture for every $k\ge2$.
More generally, we prove that if $G=(V,E)$ is a hypergraph in which each edge $F$ has size at least $k$ and weight $w(F)\ge0$, then $G$ has a $k$-partition in which each class meets edges of total weight at least $\sum_{F\in E}|F|w(F)/(|F|+k-1)$.
We also characterize all extremal hypergraphs and prove a stability result.
\end{abstract}

\section{Introduction}

Let $G$ be a graph with $m$ edges and let $k\ge2$ be an integer.
For $X\subseteq V(G)$, let $e(X)$ denote the number of edges contained in $X$.
For a partition $V_1,\ldots,V_k$ of $V(G)$, the number of edges joining distinct classes is $m-\sum_{i=1}^k e(V_i)$.
The Max $k$-Cut problem asks for a partition maximizing this number, or equivalently, minimizing $\sum_{i=1}^k e(V_i)$.
It is natural to ask how small we can make the largest of the $k$ summands.
A maximum $k$-cut need not minimize this quantity.
For example, let $G$ consist of two disjoint copies of $K_{k+1}$.
In any maximum $k$-cut of $G$, exactly one edge of each copy lies within a class.
These two edges may lie in the same class or in different classes, so that $\max_{1\le i\le k}e(V_i)$ may be either $2$ or $1$.
Problems in which several quantities are to be optimized simultaneously were called \emph{judicious partitioning problems} by Bollob\'as and Scott \cite{BS02}.
For surveys on judicious partitions, we refer the reader to Scott \cite{Scott} and Wu and Hou \cite{WH}.

Bollob\'as and Scott \cite{BS93} proved that every graph with $m$ edges admits a partition into $k$ classes, each containing at most $m/\binom{k+1}{2}$ edges.
The complete graph $K_{k+1}$ shows that this bound is best possible.
In particular, every graph with $m$ edges has a bipartition in which each class contains at most $m/3$ edges.
Equivalently, each class meets at least $2m/3$ edges, since the edges missing one class are precisely those contained in the other.
For simple graphs, Bollob\'as and Scott \cite{BS99} improved this lower bound to $3m/4-(\sqrt{8m+1}-1)/16$, with equality for complete graphs of odd order.

We now consider the corresponding problems for hypergraphs.
Let $G=(V,E)$ be a hypergraph, where $V$ is a finite set and $E$ is a family of $m$ nonempty subsets of $V$.
We allow repeated edges and count them with their multiplicities.
For $j\ge1$, let $E_j$ be the family of edges of size $j$ and let $m_j=|E_j|$.
We call $G$ \emph{simple} if its edges are distinct and \emph{$r$-uniform} if every edge has size $r$.
A \emph{$k$-partition} of $G$ is a partition $V_1,\ldots,V_k$ of $V$ into $k$ classes, some of which may be empty.
An edge $F$ \emph{meets} $X\subseteq V$ if $F\cap X\ne\emptyset$.
Let $\mu(X)$ and $d(X)$ denote the numbers of edges contained in $X$ and of edges meeting $X$, respectively.
For each integer $k\ge2$, let
\[
g_k(G)=\min_{V_1,\ldots,V_k}\max_{1\le i\le k}\mu(V_i)
\quad\text{and}\quad
h_k(G)=\max_{V_1,\ldots,V_k}\min_{1\le i\le k}d(V_i),
\]
where the minimum and maximum are taken over all $k$-partitions of $G$.
Since an edge misses $X$ if and only if it is contained in $V\setminus X$, we have $d(X)=m-\mu(V\setminus X)$.
Thus for any bipartition $V_1,V_2$ of $G$,
\[
\min\{d(V_1),d(V_2)\}=m-\max\{\mu(V_1),\mu(V_2)\}
\quad\text{and hence}\quad
h_2(G)=m-g_2(G).
\]

For $r$-uniform hypergraphs, Bollob\'as and Scott \cite{BS97} considered the following common generalization of the two problems.
Given $1\le s<k$, what is the least $t$ such that $G$ admits a $k$-partition in which the union of any $s$ classes contains at most $t$ edges?
For $s=1$, we have $t=g_k(G)$, while for $s=k-1$, we have $t=m-h_k(G)$.

For $k\ge3$, however, a partition attaining $g_k(G)$ need not attain $h_k(G)$.
To see this, let $G$ consist of two disjoint edges of size $k$.
Any partition of the $2k$ vertices into $k$ pairs attains $g_k(G)=0$.
Pairing each vertex of one edge with a vertex of the other shows that $h_k(G)=2$.
If two vertices of the same edge form a pair, then this pair meets only one edge.

In this paper, we are mainly interested in the case $r=k$ and $s=k-1$.
Consider the complete $k$-uniform hypergraph on $2k-1$ vertices.
In any $k$-partition of this hypergraph, some class contains at most one vertex and hence meets at most
\[
\binom{2k-2}{k-1}=\frac{k}{2k-1}\binom{2k-1}{k}=\frac{km}{2k-1}
\]
edges.
Bollob\'as and Thomason conjectured that this example is extremal.

\begin{conjecture}[Bollob\'as and Thomason, see {\cite{BRT,BS97,BS00}}]\label{conj:bt}
Let $k\ge2$ be an integer.
Every $k$-uniform hypergraph with $m$ edges admits a $k$-partition in which each class meets at least $km/(2k-1)$ edges.
\end{conjecture}

For $k=2$, Conjecture~\ref{conj:bt} follows from the result of Bollob\'as and Scott \cite{BS93} mentioned above.
For $k\ge3$, Bollob\'as, Reed, and Thomason \cite{BRT} proved that $h_k(G)\ge(1-1/\mathrm e)m/3$.
Bollob\'as and Scott \cite{BS00} improved this bound to $0.27m$ and stated the stronger bound $(5m-1)/9$ for $k=3$.
Haslegrave \cite{H3} pointed out a gap in the proof of the latter bound and proved Conjecture~\ref{conj:bt} for simple $3$-uniform hypergraphs, obtaining the sharp bound $3m/5$.
For $k\ge4$, Haslegrave \cite{H} showed that $h_k(G)\ge km/(3k-4)$ even if repeated edges are allowed.

For simple hypergraphs with sufficiently many edges, one may expect a stronger lower bound.
Indeed, if we assign each vertex of an $r$-uniform hypergraph independently and uniformly at random to one of $k$ classes, then each edge meets a given class with probability $1-(1-1/k)^r$.
Bollob\'as and Scott \cite{BS00,BS02} conjectured that, for fixed integers $r,k\ge2$, every simple $r$-uniform hypergraph $G$ with $m$ edges satisfies
\[
h_k(G)\ge\left(1-\left(1-\frac1k\right)^r\right)m-o(m).
\]
The complete $r$-uniform hypergraph on $n$ vertices shows that the coefficient of $m$ is best possible.
Indeed, in any $k$-partition some class contains at most $n/k$ vertices and hence misses at least $\binom{n-\lfloor n/k\rfloor}{r}=((1-1/k)^r+o(1))m$ edges.

For simple $3$-uniform hypergraphs, Bollob\'as and Scott \cite{BS97} proved that $g_k(G)\le m/k^3+O_k(m^{6/7})$.
Lin and Zeng \cite{LZ3} later reduced the error term to $O_k(m^{2/3})$.
For $k=2$, the identity $h_2(G)=m-g_2(G)$ then yields $h_2(G)\ge7m/8-O(m^{2/3})$.
Yang and Zeng \cite{YZ} further improved this bound by showing that
\[
h_2(G)\ge\frac{7m}{8}+\left(\frac{\sqrt[3]{6}}{16}-o(1)\right)m^{1/3}.
\]
For $r=k=3$, Ma and Yu \cite{MY} proved that $h_3(G)\ge0.65m-o(m)$, and Spink and Tiba \cite{ST} improved this to the asymptotically best possible bound $19m/27-O(m^{6/7})$.
For $r=k=4$, Lin and Zeng \cite{LZ4} proved that $h_4(G)\ge37m/64-O(m^{8/9})$.
Since $37/64>4/7$, their result implies Conjecture~\ref{conj:bt} for simple $4$-uniform hypergraphs with sufficiently many edges.

Conjecture~\ref{conj:bt} also has a natural weighted version.
Let $G=(V,E)$ be a hypergraph with a weight function $w\colon E\to\mathbb R_{\ge0}$.
Let $w_j=\sum_{F\in E_j}w(F)$ for $j\ge1$.
The unweighted case corresponds to assigning weight $1$ to each edge.
By adding the weights of repeated edges, we may assume that the edges of $G$ are distinct.
For $X\subseteq V$, we write
\[
\mu(X)=\sum_{\substack{F\in E\\ F\subseteq X}}w(F)
\quad\text{and}\quad
d(X)=\sum_{\substack{F\in E\\ F\cap X\ne\emptyset}}w(F),
\]
and define $g_k(G)$ and $h_k(G)$ as before.
We write $d(v)$ for $d(\{v\})$, the weighted degree of $v$.
A hypergraph is \emph{regular} if all its vertices have the same degree.

Lin and Zeng \cite{LZ} proved the following bound for weighted $k$-uniform hypergraphs.

\begin{theorem}[Lin and Zeng {\cite{LZ}}]\label{thm:linzeng}
Let $k\ge2$ be an integer and let $G$ be a $k$-uniform hypergraph with nonnegative edge weights.
Then
\[
h_k(G)\ge\frac{11-\sqrt{13}}{18}w_k.
\]
\end{theorem}

Since $(11-\sqrt{13})/18>k/(3k-4)$ for $k\ge8$, Theorem~\ref{thm:linzeng} improves Haslegrave's bound in this range.

Our first result confirms Conjecture~\ref{conj:bt} for every $k\ge2$ and characterizes all extremal hypergraphs.

\begin{theorem}\label{thm:main}
Let $k\ge2$ be an integer and let $G$ be a $k$-uniform hypergraph with $m\ge1$ edges.
Then $G$ admits a $k$-partition $V_1,\ldots,V_k$ such that
\begin{equation}\label{eq:main}
\min_{1\le i\le k}d(V_i)\ge\left\lceil\frac{km}{2k-1}\right\rceil.
\end{equation}
Moreover, $h_k(G)=km/(2k-1)$ if and only if $G$ is regular on $2k-1$ vertices after the deletion of isolated vertices.
\end{theorem}

Here equality refers to the bound in \eqref{eq:main} before rounding.
Since every vertex of a regular $k$-uniform hypergraph on $2k-1$ vertices has degree $km/(2k-1)$, the argument preceding Conjecture~\ref{conj:bt} applies to all such hypergraphs.

We shall deduce Theorem~\ref{thm:main} from a more general result for weighted hypergraphs.
In the proof of their Lemma~2, Bollob\'as and Scott \cite{BS00} showed that every hypergraph with $m_1=0$ admits a bipartition in which each class meets at least $\sum_{j\ge2}jm_j/(j+1)$ edges.
We extend their result to $k$-partitions of weighted hypergraphs in which every edge has size at least $k$.
For $r\ge1$, we write
\[
c_r=\frac{r}{r+k-1}
\quad\text{and}\quad
L=\sum_{r\ge1} c_r w_r=\sum_{F\in E}\frac{|F|w(F)}{|F|+k-1}.
\]
Unless otherwise stated, we delete all edges of weight zero and then all isolated vertices.

\begin{theorem}\label{thm:weighted}
Let $k\ge2$ and let $G=(V,E)$ be a weighted hypergraph of positive total weight in which every edge has size at least $k$.
Then
\begin{equation}\label{eq:weighted}
h_k(G)\ge L=\sum_{j\ge k}\frac{j w_j}{j+k-1}.
\end{equation}
Equality holds in \eqref{eq:weighted} if and only if $G$ is $k$-uniform and regular on $2k-1$ vertices.
\end{theorem}

When $G$ is $k$-uniform, \eqref{eq:weighted} reduces to $h_k(G)\ge kw_k/(2k-1)$, which improves Theorem~\ref{thm:linzeng} for every $k\ge2$.
Taking all edge weights equal to $1$ and using the integrality of $h_k(G)$, we obtain Theorem~\ref{thm:main}.

We also prove the following stability result for Theorem~\ref{thm:weighted}.
If the edge sizes are bounded and $h_k(G)$ is close to $L$, then almost all the weight is on edges of size $k$ contained in a set of $2k-1$ vertices whose degrees are nearly equal.

\begin{theorem}\label{thm:stab}
For fixed integers $K\ge k\ge2$, there are constants $C,\eps_0>0$ with the following property.
Let $G=(V,E)$ be a hypergraph with nonnegative edge weights summing to $1$.
Suppose that $k\le |F|\le K$ for every $F\in E$.
If $h_k(G)\le L+\eps$ for some $0\le\eps\le\eps_0$, then there is a set $U\subseteq V$ of size $2k-1$ such that
\[
\sum_{\substack{F\in E_k\\F\subseteq U}}w(F)\ge1-C\eps
\quad\text{and}\quad
\max_{v\in U}|d(v)-c_k|\le C\eps.
\]
\end{theorem}

Theorem~\ref{thm:stab} implies the following two improvements of \eqref{eq:weighted}.

\begin{corollary}\label{cor:gain}
For every $k\ge2$, there exists $\eta_k>0$ such that every simple $k$-uniform hypergraph $G$ with $m>\binom{2k-1}{k}$ edges satisfies $h_k(G)\ge(c_k+\eta_k)m$.
Moreover, for fixed $r>k$, there exists $\eta_{k,r}>0$ such that every $r$-uniform hypergraph $G$ with nonnegative edge weights summing to $1$ satisfies $h_k(G)\ge c_r+\eta_{k,r}$.
\end{corollary}

We now outline the proof of Theorem~\ref{thm:weighted}.
Let $\lambda=h_k(G)$.
Starting with $S=\emptyset$, we consider the vertices in a random order and add a vertex $v$ to $S$ if $d(S\cup\{v\})\le\lambda$.
Since $d(S)\le\lambda$ throughout this process, it suffices to show that $S$ meets each edge of size $r$ with probability at least $r/(r+k-1)$.
Indeed, in this case
\[
h_k(G)\ge\E d(S)=\sum_{F\in E}w(F)\mathbb{P}(S\cap F\ne\emptyset)\ge L.
\]

To estimate this probability, we fix an edge $F$ and associate with each $v\in F$ the family of all sets $A\subseteq V\setminus F$ such that $d(A\cup\{v\})>\lambda$.
It is impossible to choose pairwise disjoint sets from $k$ of these families.
Otherwise, by adjoining the corresponding vertices and distributing the remaining vertices arbitrarily, we would obtain a $k$-partition with $\min_i d(V_i)>\lambda$, a contradiction.
On the other hand, if $S$ misses $F$, then for each $v\in F$ the vertices accepted before $v$ form a member of the family associated with $v$.
This observation allows us to estimate the probability that $S$ misses $F$ in terms of the hitting times of these increasing families.
Using a theorem of Frankl \cite{F}, we prove a product estimate in Section~\ref{sec:product} which bounds this probability by $(k-1)/(|F|+k-1)$.

We prove Theorems~\ref{thm:weighted} and~\ref{thm:stab} in Sections~\ref{sec:weighted} and~\ref{sec:stability}, respectively.
In Section~\ref{sec:extensions}, we extend the bound on $h_k(G)$ to hypergraphs with edges of size less than $k$ and obtain a lower bound on $\min_i d(A_i)$ for $k$ suitably chosen disjoint sets of bounded total size.

\section{Preliminaries}\label{sec:preliminaries}

\subsection{Notation}

For a positive integer $n$, we write $[n]=\{1,\ldots,n\}$.
For a finite set $W$, let $2^W$ denote the family of all subsets of $W$.
A family $\calA\subseteq 2^W$ is called \emph{increasing} if $A\in\calA$ and $A\subseteq B\subseteq W$ imply $B\in\calA$.
For $0\le p\le1$, let $\mu_p(\calA)$ be the probability that a random subset of $W$ belongs to $\calA$, where each element is chosen independently with probability $p$.
For two families $\calA$ and $\calB$, their symmetric difference is $\calA\mathbin\triangle\calB=(\calA\setminus\calB)\cup(\calB\setminus\calA)$.

We assign to each $v\in W$ a label $\xi_v$ chosen independently and uniformly at random from $[0,1]$.
For $0\le p\le1$, let $W_p=\{v\in W:\xi_v\le p\}$.
As $p$ increases from $0$ to $1$, the elements of $W$ appear in a random order.
For an increasing family $\calA$, we define its \emph{hitting time} by
\[
T_{\calA}=\inf\{p\in[0,1]:W_p\in\calA\}.
\]
We take $T_{\calA}=1$ if $\calA=\emptyset$ and $T_{\calA}=0$ if $\emptyset\in\calA$.
Throughout the paper, we use the same labels $\xi_v$ for all families on the same ground set.
Thus their hitting times need not be independent.

Families $\calA_1,\ldots,\calA_k\subseteq 2^W$ are called \emph{cross dependent} if there are no pairwise disjoint sets $A_1,\ldots,A_k$ with $A_i\in\calA_i$ for each $i\in[k]$.
The families need not be distinct, and the empty set may be chosen from more than one family.

\subsection{Tools}

For $|W|=n$, the \emph{binomial norm} of $\calA\subseteq 2^W$ is $\|\calA\|=\sum_{A\in\calA}\binom{n}{|A|}^{-1}$.
The following result is due to Frankl \cite{F}.

\begin{lemma}[Frankl \cite{F}]\label{lem:frankl}
Let $\calA_1,\ldots,\calA_k\subseteq 2^W$ and let $0\le d\le n=|W|$ be an integer.
If there are no pairwise disjoint sets $A_i\in\calA_i$, $i\in[k]$, with $\sum_{i=1}^k|A_i|\le d$, then
\[
\sum_{i=1}^k\|\calA_i\|\le k(n+1)-(d+1).
\]
\end{lemma}

We shall use the following consequence of Lemma~\ref{lem:frankl}.

\begin{corollary}\label{cor:mean}
Under the assumptions of Lemma~\ref{lem:frankl}, if $\calA_1,\ldots,\calA_k$ are increasing, then
\[
\sum_{i=1}^k\E T_{\calA_i}\ge\frac{d+1}{n+1}.
\]
In particular, if $\calA_1,\ldots,\calA_k$ are increasing and cross dependent, then $\sum_{i=1}^k\E T_{\calA_i}\ge1$.
\end{corollary}

\begin{proof}
Let $Y$ be uniformly distributed on $[0,1]$ and independent of the labels $\xi_v$, $v\in W$.
For an increasing family $\calA$, we compute $\mathbb{P}(W_Y\in\calA)$ in two ways.
Given the labels of the elements of $W$, the conditional probability that $W_Y\in\calA$ is $1-T_{\calA}$.
On the other hand, by symmetry, $|W_Y|$ is equally likely to be any of $0,\ldots,n$.
Given $|W_Y|=j$, each $j$-subset of $W$ is equally likely to be $W_Y$.
It follows that
\[
1-\E T_{\calA}=\mathbb{P}(W_Y\in\calA)
=\frac{1}{n+1}\sum_{A\in\calA}\binom{n}{|A|}^{-1}
=\frac{\|\calA\|}{n+1}.
\]
Summing over the $k$ families and applying Lemma~\ref{lem:frankl}, we obtain the first assertion.
The second assertion follows by taking $d=n$.
\end{proof}

We also recall the following forms of Jensen's inequality and H\"older's inequality.

\begin{lemma}[Hardy, Littlewood, and P\'olya \cite{HLP}]\label{lem:classical}
Let $t_1,\ldots,t_r$ belong to an interval on which $g$ is strictly convex.
Then $\sum_{i=1}^r g(t_i)\ge r g((t_1+\cdots+t_r)/r)$, with equality if and only if $t_1=\cdots=t_r$.
Moreover, if $X_1,\ldots,X_r$ are bounded nonnegative random variables and $q_i\ge1$ satisfy $\sum_{i=1}^r1/q_i=1$, then
\[
\E\prod_{i=1}^r X_i\le\prod_{i=1}^r\big(\E X_i^{q_i}\big)^{1/q_i}.
\]
\end{lemma}

\section{A product estimate for increasing families}\label{sec:product}

Corollary~\ref{cor:mean} bounds the sum of the expected hitting times from below.
To estimate the probability that $S$ misses a given edge, we need an upper bound on the expected product of the random variables $1-T_{\calA_i}$.
We first consider a single increasing family.

\begin{lemma}\label{lem:moment}
Let $\calA\subseteq 2^W$ be increasing and let $t=\E T_{\calA}$.
For every real $q\ge1$, we have
\begin{equation}\label{eq:moment}
\E(1-T_{\calA})^q\le\frac{1-t}{1+(q-1)t}.
\end{equation}
If $0<t<1$ and $q>1$, then equality holds if and only if $\calA$ consists of all sets meeting a fixed nonempty subset of $W$.
\end{lemma}

\begin{proof}
We may suppose that $0<t<1$ and $q>1$, since otherwise equality holds in \eqref{eq:moment}.
Let $X=1-T_{\calA}$ and consider the increasing family
\[
\calB=\{B\subseteq W:W\setminus B\notin\calA\}.
\]
For $0<x<1$, let $h(x)=\mu_x(\calB)$.
Since $W\setminus W_{1-x}$ has the same distribution as $W_x$, we have $h(x)=\mathbb{P}(W_{1-x}\notin\calA)=\mathbb{P}(X<x)$.
Note that $\mathbb{P}(X=x)=0$, since $T_{\calA}$ is one of the labels $\xi_v$.

We choose two random subsets of $W$ independently, with inclusion probabilities $x$ and $y$, respectively.
Each element belongs to their intersection with probability $xy$, independently of the other elements.
Since $\calB$ is increasing, the intersection belongs to $\calB$ only if both sets belong to $\calB$.
Hence $h(xy)\le h(x)h(y)$.

For $0\le y\le1$, let $A(y)=\int_0^y h(z)\dd z$, and for $q\ge1$, let $I_q=\int_0^1 y^{q-1}h(y)\dd y$.
Taking expectations in $X^q=\int_0^X qy^{q-1}\dd y$, we obtain $\E X^q=1-qI_q$.
In particular, $A(1)=I_1=t$.
For fixed $0<y<1$, integrating $h(xy)\le h(x)h(y)$ with respect to $x$ yields
\begin{equation}\label{eq:integral}
\frac{A(y)}{y}=\int_0^1 h(xy)\dd x\le t h(y).
\end{equation}
We multiply both sides of \eqref{eq:integral} by $y^{q-1}$ and integrate with respect to $y$ from $0$ to $1$.
Changing the order of integration on the left, we obtain
\begin{equation}\label{eq:gap}
\frac{t-I_q}{q-1}
=\int_0^1 h(z)\frac{1-z^{q-1}}{q-1}\dd z
=\int_0^1 y^{q-2}A(y)\dd y\le tI_q.
\end{equation}
Hence $I_q\ge t/(1+(q-1)t)$, which, together with $\E X^q=1-qI_q$, implies \eqref{eq:moment}.

Suppose now that equality holds in \eqref{eq:moment}.
Then equality holds in \eqref{eq:gap}, so the continuous nonnegative function $h(x)h(y)-h(xy)$ vanishes on $(0,1)^2$.
Taking $x=y=1/2$, we see that $\calB$ is closed under intersections, since every ordered pair of subsets occurs with positive probability.
Since $0<t<1$, the family $\calB$ is nonempty and does not contain the empty set.
Thus $B_0=\bigcap_{B\in\calB}B$ is a nonempty member of $\calB$, and by monotonicity $\calB$ consists of all supersets of $B_0$.
It follows from the definition of $\calB$ that a set belongs to $\calA$ if and only if it meets $B_0$.
Conversely, if $\calA$ consists of all sets meeting $B_0$, then $h(x)=x^{|B_0|}$ and equality holds throughout the proof.
\end{proof}

We next use H\"older's inequality to pass from a single family to several families.

\begin{lemma}\label{lem:average}
Let $\calL_1,\ldots,\calL_r$ be increasing families on $W$ and let $\bar t=r^{-1}\sum_{i=1}^r\E T_{\calL_i}$.
Then
\[
\E\prod_{i=1}^r(1-T_{\calL_i})\le\frac{1-\bar t}{1+(r-1)\bar t}.
\]
If $r\ge2$ and $0<\bar t<1$, equality implies that $\E T_{\calL_i}=\bar t$ for each $i$ and that each $\calL_i$ consists of all sets meeting some nonempty $B_i\subseteq W$.
\end{lemma}

\begin{proof}
For $i\in[r]$, let $t_i=\E T_{\calL_i}$ and $X_i=1-T_{\calL_i}$.
If $t_i=1$ for some $i$, then $X_i=0$ almost surely, while if $\bar t=0$, then $X_i=1$ almost surely for every $i$.
Thus we may suppose that $\bar t>0$ and $t_i<1$ for every $i$.
Let $b_i=t_i/(1-t_i)$ and $D=\sum_{i=1}^r b_i$.
By Lemma~\ref{lem:moment}, we have $\E X_i^q\le 1/(1+qb_i)$ for every $q\ge1$.

We choose the exponents in H\"older's inequality so that these upper bounds are all equal.
If $b_i=0$, then $X_i=1$ almost surely and this factor may be omitted.
For each $i$ with $b_i>0$, let $q_i=D/b_i$.
Then $\sum_{i:b_i>0}1/q_i=1$ and $q_i b_i=D$ for every such $i$.
By H\"older's inequality in Lemma~\ref{lem:classical},
\begin{equation}\label{eq:holder}
\E\prod_{i=1}^r X_i
\le\prod_{i:b_i>0}\big(\E X_i^{q_i}\big)^{1/q_i}
\le\frac{1}{1+D}.
\end{equation}
Since $t/(1-t)$ is strictly convex on $[0,1)$, Jensen's inequality in Lemma~\ref{lem:classical} yields
\begin{equation}\label{eq:convex}
D\ge\frac{r\bar t}{1-\bar t}.
\end{equation}
Combining \eqref{eq:holder} and \eqref{eq:convex}, we obtain the desired bound.

Suppose now that $r\ge2$, $0<\bar t<1$, and equality holds.
Then equality holds in \eqref{eq:convex}, so $t_i=\bar t$ and $q_i=r$ for every $i$.
Equality in the second inequality in \eqref{eq:holder} implies equality in Lemma~\ref{lem:moment} for each $\calL_i$ with $q=r$.
The second assertion follows.
\end{proof}

Combining Corollary~\ref{cor:mean} with Lemma~\ref{lem:average}, we obtain the following product estimate.

\begin{lemma}\label{lem:product}
Let $r\ge k$ and let $\calL_1,\ldots,\calL_r$ be increasing families on $W$.
If every $k$ of these families are cross dependent, then
\begin{equation}\label{eq:product}
\E\prod_{i=1}^r(1-T_{\calL_i})\le\frac{k-1}{r+k-1}.
\end{equation}
Equality holds if and only if there is a set $B\subseteq W$ of size $k-1$ such that $\calL_i=\{A\subseteq W:A\cap B\ne\emptyset\}$ for every $i\in[r]$.
\end{lemma}

\begin{proof}
Let $t_i=\E T_{\calL_i}$ for $i\in[r]$ and let $\bar t$ be their average.
By cross dependence and Corollary~\ref{cor:mean}, the sum of any $k$ of the $t_i$ is at least one.
Summing over all choices of $k$ indices, we obtain $\binom{r-1}{k-1}\sum_i t_i\ge\binom{r}{k}$, and hence $\bar t\ge1/k$.
As $(1-t)/(1+(r-1)t)$ is strictly decreasing on $[0,1]$, \eqref{eq:product} follows from Lemma~\ref{lem:average}.

Suppose that equality holds in \eqref{eq:product}.
Then $\bar t=1/k$ and equality holds in Lemma~\ref{lem:average}.
Thus $t_i=1/k$ and each $\calL_i$ consists of all subsets of $W$ meeting some nonempty set $B_i\subseteq W$.
Since $T_{\calL_i}$ is the smallest label on $B_i$, we have $t_i=\int_0^1(1-x)^{|B_i|}\dd x=1/(|B_i|+1)$.
It follows that $|B_i|=k-1$ for every $i$.

We claim that all the $B_i$ are equal.
Suppose otherwise and choose $i,j$ with $B_i\ne B_j$.
Since $|B_i|=|B_j|$, we may choose an element of $B_i\setminus B_j$ for index $i$.
We then choose $k-2$ other indices distinct from $i,j$ and an unused element of each corresponding set in turn.
This is possible since at most $k-2$ elements have been chosen before each step.
Finally, as the first element lies outside $B_j$, at least one element of $B_j$ is still available for index $j$.
The resulting $k$ singletons are pairwise disjoint and belong to the corresponding families, contrary to cross dependence.

Conversely, suppose that $B_i=B$ for every $i$, where $|B|=k-1$.
Then all the hitting times are equal, and the common distribution function of $1-T_{\calL_i}$ is $x^{k-1}$ on $[0,1]$.
Hence the expectation in \eqref{eq:product} is $(k-1)\int_0^1x^{r+k-2}\dd x=(k-1)/(r+k-1)$.
\end{proof}

\section{Proof of Theorem~\ref{thm:weighted}}\label{sec:weighted}

Since $d(X)\le d(Y)$ whenever $X\subseteq Y$, we may extend any $k$ pairwise disjoint subsets of $V$ to a $k$-partition without decreasing the weight of the edges meeting any of them.
Thus
\[
h_k(G)=\max_{A_1,\ldots,A_k}\min_{i\in[k]}d(A_i),
\]
where the maximum is over all pairwise disjoint subsets $A_1,\ldots,A_k$ of $V$.

\subsection{A random ordering of the vertices}

We describe the construction for an arbitrary weighted hypergraph $G=(V,E)$ and a real number $\lambda\ge0$, since it will also be used in Section~\ref{sec:extensions}.

Let $\calF=\{A\subseteq V:d(A)>\lambda\}$.
Clearly, $\calF$ is increasing.
As in Section~\ref{sec:preliminaries}, we assign independent random labels to the vertices of $V$ and consider the vertices in increasing order of their labels.
Ties may be broken arbitrarily, as the labels are distinct with probability one.
Starting with $S=\emptyset$, we accept a vertex $v$ and add it to $S$ if $S\cup\{v\}\notin\calF$, and reject it otherwise.
No vertex is ever removed from $S$.
By construction, $d(S)\le\lambda$.

We next estimate the probability that $S$ misses a given edge of $G$.

\begin{lemma}\label{lem:greedy}
Let $F=\{v_1,\ldots,v_r\}$ be an edge of size $r\ge k$ and let $W=V\setminus F$.
For $i\in[r]$, let $\calL_i=\{A\subseteq W:A\cup\{v_i\}\in\calF\}$.
Then
\begin{equation}\label{eq:miss}
\mathbb{P}(S\cap F=\emptyset)\le\E\prod_{i=1}^r(1-T_{\calL_i}).
\end{equation}
If $\calF$ has no $k$ pairwise disjoint members, then every $k$ of the families $\calL_i$ are cross dependent and $\mathbb{P}(S\cap F\ne\emptyset)\ge c_r$.
\end{lemma}

\begin{proof}
Suppose that $S\cap F=\emptyset$.
For each $i\in[r]$, let $S_i$ be the set of vertices accepted before $v_i$ was considered.
Since no vertex of $F$ was accepted, $S_i\subseteq W_{\xi_{v_i}}$.
Moreover, as $v_i$ was rejected, $S_i\cup\{v_i\}\in\calF$ and hence $S_i\in\calL_i$.
It follows from the monotonicity of $\calL_i$ that $W_{\xi_{v_i}}\in\calL_i$, and so $T_{\calL_i}\le\xi_{v_i}$.

Conditional on the labels on $W$, the hitting times $T_{\calL_i}$ are fixed, whereas the labels on $F$ remain independent and uniformly distributed on $[0,1]$.
Thus the conditional probability that $T_{\calL_i}\le\xi_{v_i}$ for all $i\in[r]$ is $\prod_{i=1}^r(1-T_{\calL_i})$.
Since $S\cap F=\emptyset$ implies all these inequalities, \eqref{eq:miss} follows by taking expectations.

We now suppose that $\calF$ has no $k$ pairwise disjoint members.
Then any $k$ of the families $\calL_i$ are cross dependent.
Otherwise, we could choose pairwise disjoint sets from $k$ of these families and adjoin $v_i$ to the set chosen from $\calL_i$, obtaining $k$ pairwise disjoint members of $\calF$.
By \eqref{eq:miss} and Lemma~\ref{lem:product},
\[
\mathbb{P}(S\cap F\ne\emptyset)\ge1-\frac{k-1}{r+k-1}=c_r.\qedhere
\]
\end{proof}

\subsection{The lower bound and the cases of equality}

\begin{proof}[\textnormal{\textbf{Proof of Theorem~\ref{thm:weighted}}}]
We take $\lambda=h_k(G)$ and construct $\calF$ and $S$ as above.
By the observation at the beginning of this section, $\calF$ has no $k$ pairwise disjoint members.
Since every edge has size at least $k$ and $d(S)\le\lambda$, it follows from Lemma~\ref{lem:greedy} that
\begin{equation}\label{eq:chain}
L=\sum_{F\in E}c_{|F|}w(F)
\le\sum_{F\in E}w(F)\mathbb{P}(S\cap F\ne\emptyset)
=\E d(S)\le h_k(G).
\end{equation}

We now suppose that $h_k(G)=L$ and determine the structure of $G$.
In this case equality holds throughout \eqref{eq:chain}.
In particular, since $d(S)\le L$ and every ordering of $V$ has positive probability, we have $d(S)=L$ for every ordering.
Moreover, $\mathbb{P}(S\cap F\ne\emptyset)=c_{|F|}$ for every $F\in E$, since all edge weights are positive.

We fix an edge $F$ and consider the families associated with $F$ in Lemma~\ref{lem:greedy}.
By the proof of that lemma, equality must hold in both \eqref{eq:miss} and \eqref{eq:product}.
It follows from Lemma~\ref{lem:product} that there is a set $B_F\subseteq V\setminus F$ of size $k-1$ such that, for every $x\in F$ and $A\subseteq V\setminus F$,
\begin{equation}\label{eq:pair}
d(A\cup\{x\})>L\quad\Longleftrightarrow\quad A\cap B_F\ne\emptyset.
\end{equation}
Let $C_F=F\cup B_F$.
By \eqref{eq:pair}, all the hitting times in \eqref{eq:miss} are equal to the smallest label on $B_F$.
Thus, by the proof of Lemma~\ref{lem:greedy}, if $S$ misses $F$, then the first vertex of $C_F$ belongs to $B_F$.
Since both events have probability $(k-1)/|C_F|$ and every ordering has positive probability, the converse also holds for every ordering.

For a permutation $\pi$ of $V$ and a nonempty set $C\subseteq V$, let $v_\pi(C)$ denote the first vertex of $C$ in $\pi$.
Thus $S$ meets $F$ if and only if $v_\pi(C_F)\in F$.
Since $d(S)=L$ for every permutation $\pi$, it follows that
\begin{equation}\label{eq:order}
\sum_{F\in E:\,v_\pi(C_F)\in F}w(F)=L.
\end{equation}

Among all the sets $C_F$, $F\in E$, we choose a set $C$ of minimum size.
We claim that $C=V$.
For distinct $x,y\in C$, consider a permutation in which the vertices of $V\setminus C$ come first, followed by $x$, $y$, and the remaining vertices of $C$.
We compare \eqref{eq:order} for this permutation and the one obtained by interchanging $x$ and $y$.
If $C_F\nsubseteq C$, the first vertex of $C_F$ lies in $V\setminus C$ and hence is unchanged.
If $C_F\subseteq C$, then $C_F=C$ by the minimality of $|C|$.
Thus, after cancelling the common terms, we obtain
\begin{equation}\label{eq:regular}
\sum_{\substack{F:\,C_F=C\\x\in F}}w(F)
=\sum_{\substack{F:\,C_F=C\\y\in F}}w(F).
\end{equation}
Since $C=C_F$ for some edge $F$ of positive weight, \eqref{eq:regular} implies that every $x\in C$ lies in an edge $F$ with $C_F=C$.
For such an edge and any $y\notin C$, we have $y\notin B_F$.
Taking $A=\{y\}$ in \eqref{eq:pair} yields
\begin{equation}\label{eq:separate}
d(\{x,y\})\le L\quad\text{whenever }x\in C\text{ and }y\notin C.
\end{equation}

On the other hand, by \eqref{eq:pair}, $d(\{x,y\})>L$ whenever $x\in F'$ and $y\in B_{F'}$ for some edge $F'$.
Hence, by \eqref{eq:separate}, $x$ and $y$ either both belong to $C$ or both lie outside $C$.
Since $F'$ and $B_{F'}$ are nonempty, it follows that $C_{F'}$ is either contained in $C$ or disjoint from $C$.
In particular, no edge of $G$ meets both $C$ and $V\setminus C$.

Suppose that $C\ne V$.
Since $G$ has no isolated vertices, some edge lies outside $C$.
Thus we can choose one pair as above in $C$ and another in $V\setminus C$.
Each pair meets edges of total weight greater than $L$, and no edge meets both pairs.
Consequently, the total weight of the edges of $G$ is greater than $2L$, contradicting the fact that $c_{|F|}>1/2$ for every $F\in E$.

Thus $C=V$, and the minimality of $|C|$ implies that $C_F=V$ for every $F\in E$.
It follows that $G$ is $r$-uniform, where $r=|V|-k+1$, and \eqref{eq:regular} shows that $G$ is regular.
Summing the degrees, we obtain $d(v)=rw_r/(r+k-1)=L$ for every $v\in V$.

It remains to show that $r=k$.
Suppose for a contradiction that $r>k$.
We fix an edge $F$ and choose an edge $F'$ containing a vertex outside $F$.
Since $|V\setminus F|=k-1<r$ and $F,F'$ are distinct edges of the same size, there exist vertices $x\in F\cap F'$ and $y\in F\setminus F'$.
Then $d(\{x,y\})\ge d(y)+w(F')>L$.
Since $r-2\ge k-1$, we can pair the $k-1$ vertices of $V\setminus F$ with distinct vertices of $F\setminus\{x,y\}$.
For each such pair $\{u,v\}$ with $u\notin F$ and $v\in F$, we have $d(\{u,v\})\ge d(u)+w(F)>L$.
Together with $\{x,y\}$, these pairs form $k$ pairwise disjoint members of $\calF$, a contradiction.
Thus $r=k$ and $|V|=2k-1$.

Conversely, suppose that $G$ is regular and $k$-uniform on $2k-1$ vertices.
Since every vertex has degree $L$ and every $k$-partition has a class of size at most one, we have $h_k(G)\le L$.
Together with \eqref{eq:weighted}, this completes the proof.
\end{proof}

\section{Proof of Theorem~\ref{thm:stab}}\label{sec:stability}

In the proof of Theorem~\ref{thm:weighted}, equality in Lemma~\ref{lem:product} determined the families associated with each edge.
We first prove a stability version of this lemma.
We then compare the sets obtained for different edges to find the desired set of $2k-1$ vertices.

\subsection{Near equality in Lemma~\ref{lem:product}}

For $B\subseteq W$, let $\calU_B=\{A\subseteq W:B\subseteq A\}$.
The following consequence of the stability theorem of Ellis, Keller, and Lifshitz \cite{EKL} for the biased edge isoperimetric inequality will be useful.
We state it in terms of derivatives using the Margulis--Russo formula.

\begin{lemma}[Ellis, Keller, and Lifshitz \cite{EKL}]\label{lem:ekl}
For each $j$, let $\calB_j$ be a nonempty increasing family on a finite set $W_j$ and let $h_j(x)=\mu_x(\calB_j)$.
Suppose that the numbers $x_j$ lie in a fixed closed subinterval of $(0,1)$ and that
\[
\frac{x_jh'_j(x_j)}{h_j(x_j)}-\log_{x_j}h_j(x_j)\longrightarrow0.
\]
Then there exist sets $B_j\subseteq W_j$ such that $\mu_{x_j}(\calB_j\mathbin\triangle\calU_{B_j})\to0$.
\end{lemma}

\begin{lemma}\label{lem:local}
For fixed $r\ge k$, $0<p<1$, and $\zeta>0$, there is a constant $\tau=\tau(r,k,p,\zeta)>0$ with the following property.
Let $\calL_1,\ldots,\calL_r$ satisfy the assumptions of Lemma~\ref{lem:product}.
If
\[
\E\prod_{i=1}^r(1-T_{\calL_i})\ge 1-c_r-\tau,
\]
then, for every $i\in[r]$, we have $\emptyset\notin\calL_i$ and there is a set $B_i\subseteq W$ of size $k-1$ such that
\[
\mu_p\bigl(\calL_i\mathbin\triangle\{A\subseteq W:A\cap B_i\ne\emptyset\}\bigr)<\zeta.
\]
\end{lemma}

\begin{proof}
Suppose for a contradiction that the lemma fails for some fixed $r,k,p$ and $\zeta$.
Taking $\tau\to0$ and applying Lemma~\ref{lem:product}, we obtain a sequence of counterexamples in which the left side of \eqref{eq:product} tends to $1-c_r$.
By relabeling, we may suppose that the conclusion fails for the first family in each counterexample.

We use the notation in the proof of Lemma~\ref{lem:average}, omitting the index of the sequence.
Since the expectation is eventually positive, we may assume that $t_i<1$ for every $i$, so that $D$ is well defined.
As in the proof of Lemma~\ref{lem:product}, we have $\bar t\ge1/k$.
Combining this with \eqref{eq:holder} and \eqref{eq:convex}, we obtain
\[
\E\prod_{i=1}^r X_i\le\frac{1}{1+D}
\le\frac{1-\bar t}{1+(r-1)\bar t}
\le 1-c_r.
\]
Since the two ends of this chain have the same limit, $\bar t\to1/k$ and $D\to r/(k-1)$.
Since $D$ is bounded, each $t_i$ is bounded away from one.
Every limit point of $(t_1,\ldots,t_r)$ therefore attains equality in \eqref{eq:convex}.
By strict convexity, $t_i\to1/k$ for each $i$.

In particular, for all sufficiently large indices, none of the families contains the empty set.
Moreover, $q_i=D/b_i\to r$.
We claim that $\E X_i^{q_i}\to1-c_r$ for each $i$.
Indeed, each of these moments is at most $1/(1+D)$, which tends to $1-c_r$.
If one of them were bounded away from $1-c_r$ along a subsequence, then the same would hold for the product in the middle of \eqref{eq:holder}, since $1/q_i\to1/r$.
This contradicts $\E\prod_{i=1}^r X_i\to1-c_r$.
By the uniform continuity of $(x,q)\mapsto x^q$ on $[0,1]\times[1,r+1]$, we have $\max_{0\le x\le1}|x^{q_i}-x^r|\to0$.
Hence $\E X_i^r\to1-c_r$ for each $i$.

We now denote by $\calA_j$ the first family in the $j$th counterexample and by $W_j$ its ground set.
Let $t_j=\E T_{\calA_j}$, $\calB_j=\{B\subseteq W_j:W_j\setminus B\notin\calA_j\}$, and $h_j(x)=\mu_x(\calB_j)$.
We claim that for every $0<x<1$,
\begin{equation}\label{eq:limit}
h_j(x)\longrightarrow x^{k-1}.
\end{equation}
To prove \eqref{eq:limit}, let $A_j(x)=\int_0^x h_j(y)\dd y$ and $R_j(x)=t_jh_j(x)-A_j(x)/x$.
By \eqref{eq:integral}, $R_j(x)\ge0$.
Since $\E(1-T_{\calA_j})^r\to1-c_r$, the quantity $I_r$ in the proof of Lemma~\ref{lem:moment} tends to $c_r/r=1/(r+k-1)$.
As $t_j\to1/k$, the two sides of the inequality in \eqref{eq:gap} with $q=r$ have the same limit.
Their difference is $\int_0^1 y^{r-1}R_j(y)\dd y$, and hence this integral tends to zero.

Since $A'_j=h_j$, we have $(y^{-1/t_j}A_j(y))'=y^{-1/t_j}R_j(y)/t_j$.
For fixed $0<x<1$, integrating from $x$ to $1$ and using $A_j(1)=t_j$, we obtain
\[
t_j-x^{-1/t_j}A_j(x)=\frac1{t_j}\int_x^1 y^{-1/t_j}R_j(y)\dd y=o(1),
\]
where the last equality holds since $y^{-1/t_j}/(t_j y^{r-1})$ is uniformly bounded on $[x,1]$ for all sufficiently large $j$.
Hence $A_j(x)\to x^k/k$.
For $0<u<\min\{x,1-x\}$, the monotonicity of $h_j$ implies
\[
\frac{A_j(x)-A_j(x-u)}{u}\le h_j(x)\le\frac{A_j(x+u)-A_j(x)}{u}.
\]
Letting first $j\to\infty$ and then $u\to0$, we obtain \eqref{eq:limit}.

In fact, the convergence in \eqref{eq:limit} is uniform on $[1-p,1-p/2]$.
To see this, we divide the interval into finitely many subintervals on each of which $x^{k-1}$ varies by less than a prescribed positive number.
The assertion follows by applying \eqref{eq:limit} at the endpoints and using the monotonicity of $h_j$ on each subinterval.

To apply Lemma~\ref{lem:ekl}, let $\phi_j(x)=\log_x h_j(x)$.
Since $\phi_j(1-p)$ and $\phi_j(1-p/2)$ both tend to $k-1$, the mean value theorem yields $x_j\in(1-p,1-p/2)$ with $\phi'_j(x_j)\to0$.
Differentiating $\ln h_j(x)=\phi_j(x)\ln x$ at $x_j$, we obtain
\[
\frac{x_jh'_j(x_j)}{h_j(x_j)}-\phi_j(x_j)
=x_j\ln(x_j)\phi'_j(x_j)\longrightarrow0.
\]
It follows from Lemma~\ref{lem:ekl} that there are sets $B_j\subseteq W_j$ with $\mu_{x_j}(\calB_j\mathbin\triangle\calU_{B_j})=o(1)$.
Since $\mu_{x_j}(\calU_{B_j})=x_j^{|B_j|}$, the uniform convergence above implies that $x_j^{|B_j|}=h_j(x_j)+o(1)=x_j^{k-1}+o(1)$.
As $x_j$ is bounded away from both zero and one, the difference between $x_j^{k-1}$ and either adjacent power is bounded away from zero.
Hence $|B_j|=k-1$ for all sufficiently large $j$.

It remains to pass from $\mu_{1-x_j}$ to $\mu_p$.
Taking complements in $W_j$, we see that the sets meeting $B_j$ but not belonging to $\calA_j$ have measure $o(1)$ under $\mu_{1-x_j}$.
For each $v\in B_j$, the conditional probability of being outside $\calA_j$ given that $v$ is present is therefore at most $o(1)/(1-x_j)=o(1)$.
Since $\calA_j$ is increasing and $1-x_j\le p$, this probability cannot increase when we raise the inclusion probability of the other elements to $p$.
Summing over $v\in B_j$, we obtain the same $o(1)$ bound under $\mu_p$ for the sets meeting $B_j$ but not belonging to $\calA_j$.
On the other hand, by \eqref{eq:limit}, $\mu_p(\calA_j)=1-h_j(1-p)=1-(1-p)^{k-1}+o(1)$.
Since the family of all sets meeting $B_j$ has measure $1-(1-p)^{k-1}$ under $\mu_p$, the symmetric difference has measure $o(1)$.
This contradicts the choice of $\calA_j$.
\end{proof}

\subsection{A set of \texorpdfstring{$2k-1$}{2k-1} vertices}

Let $G$ satisfy the assumptions of Theorem~\ref{thm:stab}.
As in Section~\ref{sec:weighted}, we take $\lambda=h_k(G)$ and construct $\calF$ and $S$.
Recall that $\calF$ has no $k$ pairwise disjoint members.

Let $\rho=(1-c_K)/(100K)$.
We choose $0<p<1/k$ such that $Kp<\rho/2$ and then $\gamma>0$ such that
\[
\gamma<\min\left\{\frac{\rho}{2},\frac{(1-p)^{2K}}{2k}\right\}.
\]
Let $\zeta=p\gamma/2$ and let $\tau$ be the minimum of the constants in Lemma~\ref{lem:local} over $k\le r\le K$.
Finally, we choose $\eps_0>0$ so that $2K(1+1/\tau)\eps_0\le\rho$.

Let $E'$ consist of all edges $F$ with $\mathbb{P}(S\cap F\ne\emptyset)\le c_{|F|}+\tau$, and let $\beta=\sum_{F\in E\setminus E'}w(F)$.
To bound $\beta$, we use Lemma~\ref{lem:greedy} and the definition of $E'$ to obtain
\[
\tau\beta\le\sum_{F\in E}w(F)\big(\mathbb{P}(S\cap F\ne\emptyset)-c_{|F|}\big)
=\E d(S)-L\le\lambda-L\le\eps.
\]
Thus $\beta\le\eps/\tau<1$ by the choice of $\eps_0$, and in particular $E'\ne\emptyset$.
Let $U=\bigcup_{F\in E'}F$.
For each $F\in E'$ of size $r$, we have $\mathbb{P}(S\cap F=\emptyset)\ge1-c_r-\tau$.
Thus \eqref{eq:miss} allows us to apply Lemma~\ref{lem:local} to the families associated with $F$ in Lemma~\ref{lem:greedy}.
Since none of these families contains the empty set, $d(x)\le\lambda$ for every $x\in F$, and hence for every $x\in U$.

To compare the sets obtained from Lemma~\ref{lem:local} for different edges, we define an auxiliary graph $H$ on $V$.
We continue to use $d(X)$ for the total weight of the edges of $G$ meeting $X$.
Let $R$ be a random subset of $V$ in which each vertex is chosen independently with probability $p$.
Two distinct vertices $x,y$ are adjacent in $H$ if and only if
\[
\mathbb{P}(R\cup\{x,y\}\notin\calF)<\gamma.
\]
If $xy\in E(H)$, then $d(R\cup\{x,y\})>\lambda$ with probability at least $1-\gamma$.
It follows that
\[
(1-\gamma)\lambda\le\E d(R\cup\{x,y\})
\le d(\{x,y\})+p\sum_{v\in V}d(v)\le d(\{x,y\})+Kp,
\]
since $\sum_v d(v)=\sum_F|F|w(F)\le K$.
On the other hand, if $d(\{x,y\})>\lambda$, then every superset of $\{x,y\}$ belongs to $\calF$, and hence $xy\in E(H)$.
Since $\lambda\le1$ and $\gamma+Kp<\rho$, we obtain
\begin{equation}\label{eq:adjacent}
xy\in E(H)\ \Longrightarrow\ d(\{x,y\})\ge\lambda-\rho
\quad \text{and} \quad
xy\notin E(H)\ \Longrightarrow\ d(\{x,y\})\le\lambda
\end{equation}
for distinct $x,y\in V$.

For $x\in V$, let $N_H(x)$ denote the set of neighbors of $x$ in $H$.
A matching in $H$ is a collection of pairwise disjoint edges of $H$.

\begin{claim}\label{cl:graph}
The graph $H$ has no matching of size $k$.
Moreover, for each $F\in E'$ there is a set $B_F\subseteq V\setminus F$ of size $k-1$ such that $N_H(x)\setminus F=B_F$ for every $x\in F$.
\end{claim}

\begin{proof}
Suppose for a contradiction that $H$ has a matching of size $k$, and let $P$ be the set of its $2k$ endpoints.
Independently for each vertex outside $P$, we either assign it to one of the $k$ edges or leave it unassigned.
The probability of assignment to any particular edge is $p$, and that of no assignment is $1-kp$.
For a fixed edge $xy$ of the matching, the set of vertices assigned to $xy$ has the same distribution as $R$ conditional on $R\cap P=\emptyset$.
Since $\mathbb{P}(R\cap P=\emptyset)=(1-p)^{2k}$, the probability that this set together with $x,y$ lies outside $\calF$ is at most $\gamma/(1-p)^{2k}$.
By the union bound, the probability that at least one of the $k$ sets lies outside $\calF$ is at most $k\gamma/(1-p)^{2k}<1$.
Thus with positive probability we obtain $k$ pairwise disjoint members of $\calF$, a contradiction.

To prove the second assertion, we fix $F\in E'$ and $x\in F$.
Let $B_x$ be the set of size $k-1$ obtained by applying Lemma~\ref{lem:local} to the family $\{A\subseteq V\setminus F:A\cup\{x\}\in\calF\}$.
For $y\notin F$, the random set $(R\setminus F)\cup\{y\}$ has the same distribution as $R\setminus F$ conditional on $y\in R$.
Under this conditioning, the probability of the symmetric difference in Lemma~\ref{lem:local} is at most $\zeta/p$.

If $y\in B_x$, then $(R\setminus F)\cup\{y\}$ always meets $B_x$.
Since $\calF$ is increasing, it follows that $\mathbb{P}(R\cup\{x,y\}\notin\calF)\le\zeta/p<\gamma$, and hence $xy\in E(H)$.
If $y\notin B_x$, then $(R\setminus F)\cup\{y\}$ avoids $B_x$ with probability $(1-p)^{k-1}$.
Moreover, the event that $R$ avoids $F\setminus\{x\}$ is independent of the choices outside $F$.
Consequently,
\[
\mathbb{P}(R\cup\{x,y\}\notin\calF)
\ge(1-p)^{|F|-1}\big((1-p)^{k-1}-\zeta/p\big)>\gamma,
\]
where the last inequality follows from $(1-p)^{2K}>2k\gamma$ and $\zeta/p=\gamma/2$.
Hence $N_H(x)\setminus F=B_x$.
If two of the sets $B_x$ were different, the argument in the proof of Lemma~\ref{lem:product} would yield a matching of size $k$ between $F$ and $V\setminus F$, a contradiction.
We denote their common value by $B_F$.
\end{proof}

Since $d(\{x,y\})-d(x)$ is the weight of the edges containing $y$ but not $x$, for any $x\in A\subseteq V$ we have
\begin{equation}\label{eq:count}
d(A)\le d(x)+\sum_{y\in A\setminus\{x\}}\big(d(\{x,y\})-d(x)\big).
\end{equation}
Indeed, every edge meeting $A$ but missing $x$ is counted at least once in the sum.

\begin{claim}\label{cl:core}
For every $F\in E'$, we have $U\subseteq F\cup B_F$.
\end{claim}

\begin{proof}
We fix $F\in E'$ and write $B=B_F$.
Suppose for a contradiction that $U\setminus(F\cup B)\ne\emptyset$.
We first show that $N_H(z)=B$ for every $z\in U\setminus(F\cup B)$.
Indeed, if $zy\in E(H)$ for some $y\notin B$, then $|F\setminus\{y\}|\ge k-1$.
By Claim~\ref{cl:graph}, we can match all vertices of $B$ to distinct vertices of $F\setminus\{y\}$.
Together with $zy$, these edges form a matching of size $k$, a contradiction.
Thus $N_H(z)\subseteq B$.
On the other hand, any $F'\in E'$ containing $z$ satisfies $B_{F'}\subseteq N_H(z)$ by Claim~\ref{cl:graph}.
As $|B_{F'}|=|B|=k-1$, we have $B_{F'}=N_H(z)=B$, and hence $F'\cap B=\emptyset$.

We next show that $U\cap B=\emptyset$.
Otherwise, there is an edge $F'\in E'$ meeting $B$.
By the preceding paragraph, $F'\subseteq F\cup B$, and as $|F'|>|B|$, we also have $F'\cap F\ne\emptyset$.
Now fix $z\in U\setminus(F\cup B)$.
Since $z\notin F'$ and $z$ has a neighbor in $F'\cap B$, it follows from Claim~\ref{cl:graph} that $z\in B_{F'}$.
In particular, $z$ is adjacent to every vertex of $F'\cap F$, contradicting $N_H(z)=B$.

Moreover, $B_{F'}=B$ for every $F'\in E'$.
For $F'\nsubseteq F$, this follows by considering any vertex in $F'\setminus F$.
For $F'\subseteq F$, it follows from Claim~\ref{cl:graph} since every vertex of $F'$ is adjacent to all of $B$.

We fix $b\in B$.
Since $U\cap B=\emptyset$, we have $d(b)\le\beta$.
For any $x\in U$, we have $xb\in E(H)$, so by \eqref{eq:adjacent},
\[
d(x)\ge d(\{x,b\})-d(b)\ge\lambda-\rho-\beta>1/3,
\]
where we used $\lambda\ge L\ge c_k>1/2$ and $\beta\le\rho$.
Hence $|U|\le3K$, since $\sum_v d(v)\le K$.

We fix $x\in U$ and consider any $y\in U\setminus\{x\}$.
If some $F'\in E'$ contains $y$ but not $x$, then $x\notin B_{F'}=B$, and hence $xy\notin E(H)$ by Claim~\ref{cl:graph}.
Thus $d(\{x,y\})-d(x)\le\lambda-d(x)\le\rho+\beta$ by \eqref{eq:adjacent}.
Otherwise, every edge containing $y$ but not $x$ belongs to $E\setminus E'$, so that $d(\{x,y\})-d(x)\le\beta$.
Since $U$ contains every edge of $E'$ and $d(x)\le\lambda$, applying \eqref{eq:count} with $A=U$ yields
\[
1-\beta\le d(U)\le\lambda+3K(\rho+\beta).
\]
Since $\lambda\le c_K+\eps$ and $\eps,\beta\le\rho$, this implies $1-c_K\le(6K+2)\rho$, contrary to our choice of $\rho$.
\end{proof}

\begin{proof}[\textnormal{\textbf{Proof of Theorem~\ref{thm:stab}}}]
Let $s=|U|$ and $Z=s(\eps+\beta)$.
By Claim~\ref{cl:core}, we have $s\le |F|+k-1\le2K$ for every $F\in E'$.
Hence $Z\le2K(1+1/\tau)\eps\le\rho$ by the choice of $\eps_0$.

Each $F\in E'$ contributes $|F|w(F)$ to the sum of the degrees of the vertices in $U$.
Using $c_r(r+k-1)=r$, we obtain
\begin{equation}\label{eq:slack}
\begin{aligned}
&\sum_{x\in U}(\lambda-d(x))
+\sum_{F\in E'}c_{|F|}(|F|+k-1-s)w(F)\\
&\quad\le s\lambda-s\sum_{F\in E'}c_{|F|}w(F)
\le s(\lambda-L+\beta)\le Z.
\end{aligned}
\end{equation}
All terms on the left are nonnegative, since $d(x)\le\lambda$ for $x\in U$ and $s\le |F|+k-1$ for $F\in E'$.
It follows from the first sum that $\lambda-Z\le d(x)\le\lambda$ for every $x\in U$.
If $|F|\ne s-k+1$ for some $F\in E'$, then $|F|+k-1-s\ge1$ and $c_{|F|}>1/2$.
Hence all such edges have total weight at most $2Z$ by the second sum.

Since $1-\beta-2Z>0$, we can choose an edge $F\in E'$ of size $r=s-k+1\ge k$.
By Claim~\ref{cl:core} and the choice of $r$, we have $U=F\cup B_F$.
We claim that $r=k$.
Suppose, to the contrary, that $r>k$.
If $F$ contained an edge of $H$, we could match $B_F$ to distinct vertices among the remaining $r-2$ vertices of $F$, since $r-2\ge k-1$.
This would contradict Claim~\ref{cl:graph}.
Thus $F$ is independent in $H$, so $d(\{x,y\})\le\lambda$ for distinct $x,y\in F$ by \eqref{eq:adjacent}.
On the other hand, every edge of $E'$ meets $F$, since $|U\setminus F|=k-1$.
Applying \eqref{eq:count} with $A=F$ and any $x\in F$, we obtain
\[
1-\beta\le d(F)\le d(x)+(r-1)(\lambda-d(x))\le\lambda+(r-1)Z.
\]
Since $\lambda\le c_K+\eps$ and $\eps,\beta,Z\le\rho$, this implies $1-c_K\le(K+1)\rho$, contrary to the choice of $\rho$.
Hence $r=k$ and $s=2k-1$.

By \eqref{eq:slack}, the edges of size $k$ contained in $U$ have total weight at least $1-\beta-2Z$.
Thus $c_k\le L\le c_k+\beta+2Z$, and for every $x\in U$ we have
\[
c_k-Z\le\lambda-Z\le d(x)\le\lambda\le c_k+\eps+\beta+2Z.
\]
Since $\beta\le\eps/\tau$ and $Z\le2K(1+1/\tau)\eps$, both assertions follow by taking $C=(4K+1)(1+1/\tau)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:gain}]
Let $N=\binom{2k-1}{k}$.
For the first assertion, we take $K=k$ in Theorem~\ref{thm:stab} and assign weight $1/m$ to each edge of $G$.
Since $G$ is simple and $m\ge N+1$, the edges contained in any set of $2k-1$ vertices have total weight at most $N/m\le1-1/(N+1)$.
Let $\eta_k=\min\{\eps_0,1/(2C(N+1))\}$.
If $h_k(G)\le c_k+\eta_k$ with these weights, then by Theorem~\ref{thm:stab} some set of $2k-1$ vertices contains edges of total weight at least $1-1/(2(N+1))$, a contradiction.
Multiplying by $m$, we obtain the first assertion.

For the second assertion, we take $K=r$ in Theorem~\ref{thm:stab} and let $\eta_{k,r}=\min\{\eps_0,1/(2C)\}$.
If $h_k(G)\le c_r+\eta_{k,r}$, then edges of size $k$ have total weight at least $1/2$, contrary to $r>k$.
\end{proof}

\section{Two extensions}\label{sec:extensions}

\subsection{Edges of size less than \texorpdfstring{$k$}{k}}

The restriction on the edge sizes in Theorem~\ref{thm:weighted} is necessary.
Indeed, if $G$ consists of a single edge of size less than $k$, then $h_k(G)=0$.
We next show how much the smaller edges can contribute to the lower bound on $h_k(G)$.

For $r\ge1$ and $v\in V$, let $d_r(v)=\sum_{F\in E_r:\,v\in F}w(F)$ be the total weight of the edges of size $r$ containing $v$.
Let $D_r$ be the sum of the $k-1$ largest values of $d_r(v)$, including zeros if $|V|<k-1$.
Since $\sum_{v\in V}d_r(v)=rw_r$, we have $D_r\le rw_r$.

\begin{theorem}\label{thm:small}
For every hypergraph $G$ with nonnegative edge weights,
\[
h_k(G)\ge
\sum_{\substack{F\in E\\ |F|\ge k}}\frac{|F|w(F)}{|F|+k-1}
+\sum_{r=1}^{k-1}\frac{rw_r-D_r}{r+k-1}.
\]
\end{theorem}

When $k=2$, the lower bound in Theorem~\ref{thm:small} reduces to $(w_1-D_1)/2+\sum_{r\ge2}rw_r/(r+1)$.
Since the edges missing one class lie in the other, this also follows from the bound of Lin and Zeng \cite{LZ4} on $g_2(G)$.
For any positive integer $a$, equality holds for $ak-1$ distinct singleton edges of weight one, since both sides are $a-1$.

\begin{proof}[Proof of Theorem~\ref{thm:small}]
We may suppose that the total edge weight is positive.
As in Section~\ref{sec:weighted}, let $\lambda=h_k(G)$ and consider $\calF$ and $S$.
By Lemma~\ref{lem:greedy}, $S$ meets each edge of size $r\ge k$ with probability at least $c_r$.
To estimate the contribution of the smaller edges, we consider the vertices accepted before the first rejection.

Let $n=|V|$ and $T=T_{\calF}$.
Since $\calF$ has no $k$ pairwise disjoint members, applying Corollary~\ref{cor:mean} to $k$ copies of $\calF$ yields $\E T\ge1/k$.
Every vertex with label smaller than $T$ belongs to $S$, since every initial segment preceding $T$ lies outside $\calF$.

We fix $1\le r<k$ and introduce $r-1$ auxiliary labels, each uniformly distributed on $[0,1]$ and independent of all other labels.
These labels do not affect $S$.
Let $\tau$ be the minimum of $T$ and the auxiliary labels, with $\tau=T$ if $r=1$.
For $v\in V$, let
\[
a_r=\E\tau\quad \text{and} \quad p_{v,r}=\mathbb{P}(\xi_v<\tau).
\]
Conditioning on $T$ and applying Lemma~\ref{lem:moment} with $q=r$, we obtain
\begin{equation}\label{eq:ak}
a_r=\E\int_0^T(1-x)^{r-1}\dd x
=\frac{1-\E(1-T)^r}{r}\ge\frac1{r+k-1},
\end{equation}
where the last inequality follows from $\E T\ge1/k$ and the monotonicity of $(1-t)/(1+(r-1)t)$.

We first show that $p_{v,r}\le a_r$ for every $v\in V$.
For $v\in V$, let $\calF_v=\{A\subseteq V\setminus\{v\}:A\cup\{v\}\in\calF\}$.
Given $\xi_v=x$, we have $\xi_v<\tau$ if and only if all the auxiliary labels exceed $x$ and the initial segment up to and including $v$ lies outside $\calF$.
Together with the identity $a_r=\int_0^1\mathbb{P}(\tau>x)\dd x$, this implies that
\begin{equation}\label{eq:integrals}
p_{v,r}=\int_0^1(1-x)^{r-1}(1-\mu_x(\calF_v))\dd x
\quad \text{and} \quad
a_r=\int_0^1(1-x)^{r-1}(1-\mu_x(\calF))\dd x.
\end{equation}
Since $\calF$ is increasing, $\mu_x(\calF_v)\ge\mu_x(\calF)$, and hence $p_{v,r}\le a_r$.

To estimate the sum of the differences $a_r-p_{v,r}$, we order the $n+r-1$ labels, including the auxiliary ones.
Let $J$ be the first position at which either an auxiliary label occurs or the vertices seen so far form a member of $\calF$.
If neither event occurs, let $J=n+r$.
Since exactly $J-1$ vertices have labels smaller than $\tau$, we have $\sum_v p_{v,r}=\E(J-1)$.

We now insert one more independent label chosen uniformly at random from $[0,1]$.
Given the order of the original labels, each of the $n+r$ possible positions of the new label is equally likely, and exactly $J$ of them place it before $\tau$.
This also holds when $J=n+r$, since in this case $\tau=1$.
On the other hand, the probability that the new label is smaller than $\tau$ is $\E\tau=a_r$.
Hence $(n+r)a_r=\E J$, and by \eqref{eq:ak} we obtain
\begin{equation}\label{eq:deficit}
\sum_{v\in V}(a_r-p_{v,r})=na_r-\E(J-1)=1-ra_r\le(k-1)a_r.
\end{equation}

We next show that for every edge $F$ of size $r$,
\begin{equation}\label{eq:swap}
\mathbb{P}(S\cap F\ne\emptyset)\ge\sum_{v\in F}p_{v,r}.
\end{equation}
For $v\in F$, let $\mathcal E_v$ be the event that $v$ comes first among the vertices of $F$ and is accepted.
As these events are disjoint and each implies that $S$ meets $F$, it suffices to prove that $\mathbb{P}(\mathcal E_v)\ge p_{v,r}$.

We fix $v\in F$ and interchange the labels on $F\setminus\{v\}$ with the auxiliary labels according to a fixed bijection.
Suppose that $\xi_v<\tau$ before the interchange.
Then every auxiliary label exceeds $\xi_v$, so $v$ is the first vertex of $F$ in the new order.
As no label outside $F$ has changed, the new initial segment through $v$ is contained in the old one.
The latter lies outside $\calF$, so by monotonicity $v$ is accepted.
Since the interchange preserves the joint distribution of the labels, $\mathbb{P}(\mathcal E_v)\ge p_{v,r}$, proving \eqref{eq:swap}.

Since $0\le p_{v,r}\le a_r$, the coefficients $1-p_{v,r}/a_r$ lie in $[0,1]$, and by \eqref{eq:deficit} their sum is at most $k-1$.
Hence $\sum_v d_r(v)(1-p_{v,r}/a_r)\le D_r$.
Indeed, transferring weight from a smaller degree to a larger one never decreases the sum, so a maximum is attained by assigning coefficient one to the $k-1$ largest degrees and zero to the others, padding with zeros if necessary.
Recalling that $\sum_{v\in V}d_r(v)=rw_r$, we deduce from \eqref{eq:swap} and \eqref{eq:ak} that
\[
\sum_{F\in E_r}w(F)\mathbb{P}(S\cap F\ne\emptyset)
\ge\sum_{v\in V}d_r(v)p_{v,r}
\ge a_r(rw_r-D_r)
\ge\frac{rw_r-D_r}{r+k-1}.
\]
Summing over $r<k$ and adding the contribution of the edges of size at least $k$, we obtain the desired bound since $\E d(S)\le h_k(G)$.
\end{proof}

The following bound may be stronger when the vertices of largest degree depend on $r$.

\begin{corollary}\label{cor:delta}
Let $G$ have at least one vertex and let $\Delta=\max_{v\in V}\sum_{r=1}^{k-1}d_r(v)$.
Then $h_k(G)\ge L-(k-1)\Delta/k$, and the coefficient of $\Delta$ is best possible.
\end{corollary}

\begin{proof}
We use the notation in the proof of Theorem~\ref{thm:small}.
Since $\mu_x(\calF_v)\ge\mu_x(\calF)$ and $(1-x)^{r-1}\le1$, it follows from \eqref{eq:integrals} that $a_r-p_{v,r}\le a_1-p_{v,1}$.
Thus, by the definition of $\Delta$ and \eqref{eq:deficit} with $r=1$, we have
\[
\sum_{r=1}^{k-1}\sum_{v\in V}d_r(v)(a_r-p_{v,r})
\le\Delta\sum_{v\in V}(a_1-p_{v,1})
=\Delta(1-a_1)\le\frac{k-1}{k}\Delta.
\]
As $ra_r\ge c_r$ by \eqref{eq:ak}, the desired inequality now follows from \eqref{eq:swap} and Lemma~\ref{lem:greedy}.
For $k-1$ distinct singleton edges of weight one, $h_k(G)=0$, $L=(k-1)/k$, and $\Delta=1$, showing that the coefficient is best possible.
\end{proof}

\subsection{Disjoint sets of bounded total size}

Any $k$ pairwise disjoint sets $A_1,\ldots,A_k$ can be extended to a $k$-partition.
How large can we make $\min_{i\in[k]}d(A_i)$ if $\sum_{i=1}^k|A_i|\le b$?

\begin{theorem}\label{thm:budget}
Under the assumptions of Theorem~\ref{thm:weighted}, let $n=|V|$ and let $k\le b\le n$ be an integer.
For $k\le r\le n$, let $\alpha_r=\min\{1,(b-k+1)/(n-r+1)\}$.
Then there are pairwise disjoint sets $A_1,\ldots,A_k\subseteq V$ with $\sum_{i=1}^k|A_i|\le b$ such that
\[
\min_{i\in[k]}d(A_i)\ge\sum_{r=k}^n\frac{r\alpha_r}{k+(r-1)\alpha_r}w_r.
\]
\end{theorem}

When $b=n$, we have $\alpha_r=1$ for every $k\le r\le n$, so that the bound reduces to \eqref{eq:weighted}.

\begin{proof}
Let $\lambda$ be the maximum of $\min_{i\in[k]}d(A_i)$ over all pairwise disjoint sets $A_1,\ldots,A_k\subseteq V$ with $\sum_{i=1}^k|A_i|\le b$.
We construct $\calF$ and $S$ as in Section~\ref{sec:weighted}.
By the choice of $\lambda$, no $k$ pairwise disjoint members of $\calF$ have total size at most $b$.

We fix an edge $F$ of size $r$ and consider the $r$ families on $V\setminus F$ defined in Lemma~\ref{lem:greedy}.
We cannot choose disjoint sets of total size at most $b-k$ from $k$ of these families, since adjoining the corresponding vertices of $F$ would contradict the choice of $\lambda$.
Applying Corollary~\ref{cor:mean} with $d=\min\{b-k,n-r\}$, we see that the sum of any $k$ of the expected hitting times is at least $(d+1)/(n-r+1)=\alpha_r$.
Averaging over all choices of $k$ indices, as in the proof of Lemma~\ref{lem:product}, we obtain $\bar t\ge\alpha_r/k$.
It now follows from \eqref{eq:miss} and Lemma~\ref{lem:average} that
\[
\mathbb{P}(S\cap F\ne\emptyset)\ge1-\frac{1-\alpha_r/k}{1+(r-1)\alpha_r/k}
=\frac{r\alpha_r}{k+(r-1)\alpha_r}.
\]
Multiplying by $w(F)$ and summing over $F\in E$ proves the result, since $\E d(S)\le\lambda$.
\end{proof}

\section{Concluding Remarks}

The dependence on the maximum edge size in Theorem~\ref{thm:stab} is necessary.
Indeed, let $G$ consist of a single edge of size $K>k$ and weight one.
Then $h_k(G)=1$ and $h_k(G)-L=(k-1)/(K+k-1)$.
Thus $h_k(G)-L$ tends to zero as $K$ tends to infinity, although $G$ contains no edge of size $k$.

Even when $K=k$, the error term in the first assertion of Theorem~\ref{thm:stab} cannot be replaced by $o(\eps)$.
To see this, let $N=\binom{2k-1}{k}$ and $0<\delta<1/(N+1)$.
We assign weight $(1-\delta)/N$ to each edge of the complete $k$-uniform hypergraph on a set $U$ of $2k-1$ vertices and add one edge of size $k$ and weight $\delta$ disjoint from $U$.
In any $k$-partition, some class contains at most one vertex of $U$ and hence meets edges of total weight at most $c_k(1-\delta)+\delta$.
Conversely, by partitioning $U$ into $k$ nonempty classes and adding one vertex of the new edge to each class, we attain this bound.
It follows that
\[
h_k(G)=c_k(1-\delta)+\delta
\quad \text{and} \quad h_k(G)-L=(1-c_k)\delta.
\]
Any set of $2k-1$ vertices other than $U$ fails to contain at least one edge of weight $(1-\delta)/N>\delta$.
Thus the minimum total weight of the edges not contained in a set of $2k-1$ vertices is exactly $\delta$.

Finally, for fixed $r>k$, what is the largest constant $c$ such that every weighted $r$-uniform hypergraph of total weight one admits a $k$-partition in which each class meets edges of total weight at least $c$?
By Corollary~\ref{cor:gain}, $c>r/(r+k-1)$.

\section*{Declaration on the Use of AI}
The author used ChatGPT (GPT-6.3) to assist in discussing proof strategies, checking proofs, and improving the exposition.

\pdfbookmark[1]{\refname}{references}


\begin{thebibliography}{99}
\setlength{\itemsep}{2.1pt}
\small

\bibitem{BRT}
B.~Bollob\'as, B.~A.~Reed, A.~Thomason,
\newblock An extremal function for the achromatic number,
\newblock in Graph Structure Theory, Contemp. Math. {\bf 147}, American Mathematical Society, Providence, RI, 1993, pp.~161--165.

\bibitem{BS93}
B.~Bollob\'as, A.~D.~Scott,
\newblock Judicious partitions of graphs,
\newblock Period. Math. Hungar. {\bf 26} (2) (1993) 125--137.

\bibitem{BS97}
B.~Bollob\'as, A.~D.~Scott,
\newblock Judicious partitions of hypergraphs,
\newblock J. Combin. Theory Ser. A {\bf 78} (1997) 15--31.

\bibitem{BS99}
B.~Bollob\'as, A.~D.~Scott,
\newblock Exact bounds for judicious partitions of graphs,
\newblock Combinatorica {\bf 19} (1999) 473--486.

\bibitem{BS00}
B.~Bollob\'as, A.~D.~Scott,
\newblock Judicious partitions of 3-uniform hypergraphs,
\newblock European J. Combin. {\bf 21} (2000) 289--300.

\bibitem{BS02}
B.~Bollob\'as, A.~D.~Scott,
\newblock Problems and results on judicious partitions,
\newblock Random Structures Algorithms {\bf 21} (2002) 414--430.

\bibitem{EKL}
D.~Ellis, N.~Keller, N.~Lifshitz,
\newblock On a biased edge isoperimetric inequality for the discrete cube,
\newblock J. Combin. Theory Ser. A {\bf 163} (2019) 118--162.

\bibitem{F}
P.~Frankl,
\newblock Extremal set theory for the binomial norm,
\newblock J. Combin. Theory Ser. A {\bf 170} (2020) Paper No.~105144.

\bibitem{HLP}
G.~H.~Hardy, J.~E.~Littlewood, G.~P\'olya,
\newblock Inequalities,
\newblock second edition, Cambridge University Press, Cambridge, 1952.

\bibitem{H3}
J.~Haslegrave,
\newblock The Bollob\'as--Thomason conjecture for 3-uniform hypergraphs,
\newblock Combinatorica {\bf 32} (4) (2012) 451--471.

\bibitem{H}
J.~Haslegrave,
\newblock Judicious partitions of uniform hypergraphs,
\newblock Combinatorica {\bf 34} (2014) 561--572.

\bibitem{LZ3}
S.~Lin, Q.~Zeng,
\newblock The $O(m^{2/3})$ error term for judicious partitions of 3-uniform hypergraphs,
\newblock \mbox{\href{https://arxiv.org/abs/2610.09864}{arXiv:2610.09864}}, 2026.

\bibitem{LZ4}
S.~Lin, Q.~Zeng,
\newblock On several judicious partitioning problems of graphs and hypergraphs,
\newblock \mbox{\href{https://arxiv.org/abs/2610.19800}{arXiv:2610.19800}}, 2026.

\bibitem{LZ}
S.~Lin, Q.~Zeng,
\newblock Judicious $r$-partitions of $r$-uniform hypergraphs,
\newblock \mbox{\href{https://arxiv.org/abs/2611.13660}{arXiv:2611.13660}}, 2026.

\bibitem{MY}
J.~Ma, X.~Yu,
\newblock Partitioning 3-uniform hypergraphs,
\newblock J. Combin. Theory Ser. B {\bf 102} (2012) 212--232.

\bibitem{Scott}
A.~D.~Scott,
\newblock Judicious partitions and related problems,
\newblock in B.~S.~Webb (Ed.), Surveys in Combinatorics 2005, London Math. Soc. Lecture Note Ser. {\bf 327}, Cambridge University Press, Cambridge, 2005, 95--118.

\bibitem{ST}
H.~Spink, M.~Tiba,
\newblock Judiciously 3-partitioning 3-uniform hypergraphs,
\newblock Random Structures Algorithms {\bf 56} (2020) 1205--1221.

\bibitem{WH}
S.~Wu, J.~Hou,
\newblock Graph partitioning: an updated survey,
\newblock AKCE Int. J. Graphs Comb. {\bf 20} (2023) 9--19.

\bibitem{YZ}
Z.~Yang, Q.~Zeng,
\newblock Maximum cuts and judicious bipartitions of 3-uniform hypergraphs,
\newblock \mbox{\href{https://arxiv.org/abs/2612.39569}{arXiv:2612.39569}}, 2026.

\end{thebibliography}
\end{document}